\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Fixed-angle stability for hyperplane sections of ell-p balls},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\sech}{sech}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\wh}{\widehat}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title{Fixed-angle stability for hyperplane sections of \(\ell_p\) balls}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the largest central hyperplane section of the unit ball of
$\ell_p^n$ among normals making a prescribed angle $\arctan(t/p)$ with
$(e_1+e_2)/\sqrt2$. For every $T>0$ the result holds simultaneously
for $n\ge3$, $0<t\le T$ and all sufficiently large real $p$ depending
only on $T$. The maximizing normals have equal first two coordinates
and equal absolute values in the remaining coordinates. We give an
explicit dimension-free lower bound for the volume deficit in terms
of the imbalance of the first two coordinates and the dispersion of
the remaining squared coordinates. The proof approximates a rescaled
section integral through four derivatives by an expectation of
$\log\cosh$ against a sum of independent uniforms. We also identify
the Gaussian limit of the optimal deficit over dimensions and
characterize all asymptotically minimizing perturbations.
\end{abstract}

\section{Introduction}

Ball's cube slicing theorem \cite{Ball} gives a central hyperplane
section of largest volume by taking the normal $b=(e_1+e_2)/\sqrt2$.
The same normal maximizes the section volume of the unit ball of
$\ell_p^n$ for all sufficiently large $p$, uniformly in the dimension
\cite{ENTcube}. How should one tilt this hyperplane through a prescribed
small angle to lose as little volume as possible? Even among tilts that
keep the first two coordinates of the normal equal, one can put the
entire displacement in a single coordinate or distribute it over all
the remaining coordinates. We show that equal distribution is optimal
and quantify the loss for every other tilt.

\subsection{The fixed-angle inequality}

For $1\le p<\infty$ and a unit vector $a\in\R^n$, write
\[
 B_p^d=\Big\{x\in\R^d:\ \sum_{i=1}^d |x_i|^p\le1\Big\},
 \qquad
 A_p(a)=\frac{\vol_{n-1}(B_p^n\cap a^\perp)}
                  {\vol_{n-1}(B_p^{n-1})}.
\]
Let $n\ge3$, $u=(e_1-e_2)/\sqrt2$ and $m=n-2$. We identify
$\R^m$ with the span of $e_3,\ldots,e_n$ and call its coordinates
the tail. For $h\in\R$ and $z\in\R^m$ put
\begin{equation}\label{eq:normal}
 \begin{aligned}
 t^2&=h^2+\norm{z}_2^2, & D&=\sqrt{1+t^2/p^2},\\
 a(h,z)&=\frac{1}{D}\left(b+\frac{hu+z}{p}\right),
 & z^*&=\frac{t}{\sqrt m}\sum_{j=3}^n e_j .
 \end{aligned}
\end{equation}
Here $t\ge0$. At fixed $t$, these vectors $a(h,z)$ exhaust the unit
normals at angle $\arctan(t/p)$ to $b$. Indeed, their components along
$b$ and in $b^\perp$ have lengths $1/D$ and $t/(pD)$, respectively,
and $hu+z$ runs over the sphere of radius $t$ in $b^\perp$.

\begin{theorem}[Fixed-angle stability]\label{thm:main}
For every $T>0$ there is a finite $p_T$ such that for every $n\ge3$,
every real $p\ge p_T$ and all $(h,z)$ with $0<t\le T$,
\begin{equation}\label{eq:main}
 p\big[A_p(a(0,z^*))-A_p(a(h,z))\big]
 \ \ge\ c_T\left[h^2+\sum_{j=3}^n
       \left(z_j^2-\frac{\norm{z}_2^2}{m}\right)^2\right],
\end{equation}
where
\begin{equation}\label{eq:constant}
 c_T=\frac{\sqrt2}{1440}\sech^2(2T)\frac{\tanh(2T)}{2T}.
\end{equation}
The maximizing normals at this angle are exactly those with
$h=0$ and $|z_j|=t/\sqrt m$ for $3\le j\le n$.
\end{theorem}

The two terms in \eqref{eq:main} distinguish losses of different
orders in $t$. For example, taking $hu+z=tu$ in \eqref{eq:normal} incurs a loss of
at least $c_Tt^2$ in the scaled volume, whereas the lower bound for
the displacement $te_3$ is $c_Tt^4(1-1/m)$. We will also obtain an
upper bound of the same form with a constant $C_T$
(Corollary~\ref{cor:upper}).
The threshold $p_T$ in our proof is existential.

\subsection{The limiting deficit}

Let $U_3,\ldots,U_n$ be independent uniforms on $[-1,1]$. Write
$f(x)=\log\cosh x$ and set
\begin{equation}\label{eq:loss}
 \begin{aligned}
 J_p(h,z)&=p\big[A_p(b)-A_p(a(h,z))\big],\\
 F(h,z)&=\sqrt2\,\E f\left(h+\frac{1}{\sqrt2}\sum_{j=3}^n z_jU_j\right).
 \end{aligned}
\end{equation}
For a standard normal random variable $G$, put
\[
 \Lambda(t)=\sqrt2\,\E f(tG/\sqrt6),\qquad
 I_p^*(t)=\inf_{\substack{m\ge1,\ z\in\R^m,\ h\in\R\\
                         h^2+\norm{z}_2^2=t^2}}J_p(h,z).
\]

\begin{theorem}[Limiting deficit]\label{thm:limit}
For each $T>0$, the expansion
\begin{equation}\label{eq:approx}
 J_p(h,z)=F(h,z)+O_T(p^{-1})
 \qquad (n\ge3,\ h^2+\norm{z}_2^2\le T^2)
\end{equation}
holds uniformly as $p\to\infty$. Inequality \eqref{eq:main} holds also with left-hand
side $F(h,z)-F(0,z^*)$. At fixed $0<t\le T$ the infimum of $F$ over
all dimensions and all perturbations of length $t$ equals $\Lambda(t)$,
and
\begin{equation}\label{eq:gaussgap}
 F(h,z)-\Lambda(t)\ge c_T\Big(h^2+\sum_{j=3}^n z_j^4\Big).
\end{equation}
Along any sequence of length $t$ with dimensions allowed to vary,
$F(h,z)\to\Lambda(t)$ if and only if $h\to0$ and $\norm{z}_\infty\to0$.
Moreover $I_p^*(t)=\Lambda(t)+O_T(p^{-1})$. Along sequences with
$p\to\infty$ at this same length, each of the conditions
$J_p(h,z)-I_p^*(t)\to0$ and $J_p(h,z)\to\Lambda(t)$ is equivalent to
$h\to0$ and $\norm{z}_\infty\to0$.
\end{theorem}

\subsection{Related results}

Chasapis, Nayar and Tkocz \cite{CNT} proved dimension-free stability
for Ball's cube slicing theorem. For finite $p$, the uniform
maximality result of Eskenazis, Nayar and Tkocz \cite{ENTcube} was
followed by the sharp dimension-free threshold of Brazitikos and
Eskenazis \cite{BE}. A recent preprint of Hernanz
\cite[Theorems~1.3--1.5]{Hernanz} reports a solution of the unrestricted
maximization problem for each $n\ge3$ and $p>2$, including a
classification of all maximizers for $2<p\le26.3$. At a prescribed
positive angle the normal $b$ is excluded. A lower bound on $J_p$
alone generally leaves the ordering of two sections at that angle
undetermined.

There are related comparison results for sums of independent random
variables. Let $\xi_1,\ldots,\xi_m$ be independent uniform vectors
on the unit sphere of $\R^d$, $d\ge2$. For $r>2$ and $\sum_j a_j^2=1$,
Jakimiuk, Tang and Tkocz \cite[Theorem~2]{JTT} bounded the gap between
the maximum of $\E\norm{\sum_j a_j\xi_j}_2^r$ and its value at $a$
from below by a positive multiple of $\sum_j(a_j^2-1/m)^2$ depending
only on $r,d$. A uniform variable on $[-1,1]$ is a coordinate of
a uniform vector on the two-dimensional unit sphere. Here the function
of the sum is $\log\cosh$, and equal coefficients minimize the
expectation at $h=0$.

The inequality $F(0,z)\ge\Lambda(\norm{z}_2)$ also follows from
the reverse comparison in \cite[Theorem~6]{ENTmoments}. Indeed, $f$
is even and $f'''(x)=-2\sech^2(x)\tanh(x)\le0$ for $x\ge0$.
After omitting zero coefficients, one compares $z_jU_j/\sqrt2$
with centered Gaussians of the same variances $z_j^2/6$.
Our proof of \eqref{eq:gaussgap} uses the finite-dimensional
comparison and includes the displacement in the $u$ direction.

\subsection{Proof outline}

At the scale $1/p$, the two coordinates of the section integral
corresponding to $e_1,e_2$ produce the function $\log\cosh$.
The other coordinates converge in law to independent uniforms.
An additive error of order $1/p$ in \eqref{eq:approx} can exceed
the entire deficit in \eqref{eq:main}, even at a fixed positive $t$.
We therefore remove the graph area factor $D$ and work with
\begin{equation}\label{eq:P}
 P_p(h,z)=p\big[A_p(b)-D^{-1}A_p(a(h,z))\big].
\end{equation}
We prove the following stronger approximation.

\begin{proposition}\label{prop:derivatives}
If $p\ge\max\{10,2T+4\}$, then for every ordinary coordinate
derivative of order at most four,
\begin{equation}\label{eq:derivatives}
 \sup_{h^2+\norm{z}_2^2\le T^2}
 \big|\partial^\gamma(P_p-F)(h,z)\big|\le C_T/p,
 \qquad 0\le|\gamma|\le4 .
\end{equation}
The same constant works for every dimension and all choices of
indices, including repeated indices.
\end{proposition}

Section~\ref{sec:squares} explains why four derivatives suffice.
In squared coordinates we first distribute $h^2$ equally among the
tail squares, preserving their deviations from the mean. We then
contract those deviations to zero. The first step requires a strict
inequality between first derivatives. The second requires control of
the difference of two first derivatives divided by the difference
of the corresponding squares. Section~\ref{sec:geometry} proves these
comparisons for the function $F$ in \eqref{eq:loss} and deduces Theorem~\ref{thm:main} from
Proposition~\ref{prop:derivatives}. Sections~\ref{sec:kernel}
and~\ref{sec:average} prove the proposition. In
Section~\ref{sec:dimensions} we pass to the infimum over dimensions.

Throughout, $C,c$ denote positive absolute constants and $C_T$ denotes
a positive constant depending only on $T$. These constants may change
from line to line. Unspecified coordinate sums run over the tail.

\section{Comparison in squared coordinates}\label{sec:squares}

For a function $H$ even in each coordinate, put $q=h^2$ and $y_i=z_i^2$.
We work with the function and domain
\[
 \wh H(q,y)=H\big(\sqrt q,(\sqrt{y_i})_i\big),\qquad
 \mathcal S_T=\Big\{(q,y)\ge0:q+\sum_i y_i\le T^2\Big\}.
\]
We use $\partial_i$ for $\partial_{y_i}$ when acting on functions
of the squares. We need derivatives up to the boundary of
$\mathcal S_T$.

\begin{lemma}\label{lem:squares}
Let $H$ be separately even and $C^4$ on a neighborhood of the
closed ball of radius $T$ about zero. In generic coordinates $x$
with $s_i=x_i^2$, put $x=\sqrt s$ and let $x^{i,v}$ denote $x$ with
its $i$th coordinate multiplied by $v$. Subscripts on $H$ denote
ordinary partial derivatives. Then
\begin{equation}\label{eq:squares}
 \begin{aligned}
 \partial_{s_i}\wh H
   &=\frac12\int_0^1 H_{ii}(x^{i,v})\dd v,\\
 \partial_{s_i s_j}\wh H
   &=\frac14\int_0^1\!\int_0^1
         H_{iijj}((x^{i,v})^{j,w})\dd w\dd v
       &&(i\ne j),\\
 \partial_{s_i s_i}\wh H
   &=\frac14\int_0^1 v^2\int_0^1 H_{iiii}(x^{i,vw})\dd w\dd v .
 \end{aligned}
\end{equation}
These derivatives extend continuously to the faces, where derivatives
in a vanishing coordinate are taken from the right.
\end{lemma}

\begin{proof}
For $x_i>0$, write $\partial_{s_i}\wh H=H_i(x)/(2x_i)$ and use
oddness of $H_i$ in $x_i$ to obtain the first formula. Applying it
in a second coordinate gives the mixed derivative. Differentiating
in $s_i$ again gives the integrand $vH_{iii}(x^{i,v})/(4x_i)$.
Oddness of $H_{iii}$ gives the last identity. Each integral is
continuous up to the boundary. The fundamental theorem of calculus
in one variable, with the lower endpoint tending to zero, identifies
the extensions with the one-sided derivatives. Thus the formulas
also permit integration along segments in closed faces.
\end{proof}

A cancellation due to permutations will be useful. Suppose $H_0(q,y)$
is symmetric in the tail squares, with all second partial derivatives
in $y$ continuous up to the faces and bounded by $B$ in absolute
value. Then
\begin{equation}\label{eq:cancel}
 |(\partial_i-\partial_j)H_0(q,y)|\le 2B|y_i-y_j|.
\end{equation}
Indeed, replace $y_i,y_j$ by their mean to form $\bar y$. The
derivative difference vanishes at $\bar y$ by symmetry. Along the
segment $\bar y+v(y-\bar y)$, $0\le v\le1$, its derivative equals
\[
 \frac{y_i-y_j}{2}
    \big(\partial_{ii}-2\partial_{ij}+\partial_{jj}\big)H_0 .
\]
Integration proves \eqref{eq:cancel}. The integral after division by
$y_i-y_j$ extends continuously even when both squares tend to zero.

\begin{lemma}\label{lem:paths}
Suppose $H_0$ has continuous first derivatives on $\mathcal S_T$
in the above sense. Assume that for some $A,B>0$,
\begin{align}
 \partial_qH_0-\partial_iH_0&\ge A
        &&\text{on }\mathcal S_T,\label{eq:gap1}\\
 (\partial_i-\partial_j)H_0(0,y)&\ge B(y_i-y_j)
        &&\text{if }y_i\ge y_j .\label{eq:gap2}
\end{align}
For $q+\sum_i y_i=t^2\le T^2$, put $\mu=t^2/m$ and
$d_j=y_j-m^{-1}\sum_i y_i$. Then
\begin{equation}\label{eq:paths}
 H_0(q,y)-H_0(0,\mu\one)\ge Aq+\frac{B}{2}\sum_j d_j^2 ,
\end{equation}
where $\one$ is the vector of ones in $\R^m$. If the inequalities
in \eqref{eq:gap1} and \eqref{eq:gap2} are reversed, the bound in
\eqref{eq:paths} reverses as well.
\end{lemma}

\begin{proof}
Along $(q-v,y+(v/m)\one)$, $0\le v\le q$, the derivative is
$-\partial_qH_0+m^{-1}\sum_i\partial_iH_0\le-A$. The endpoint is
$(0,w)$ with $w=\mu\one+d$, so $H_0(q,y)-H_0(0,w)\ge Aq$.

Now put $w(v)=\mu\one+vd$ for $0\le v\le1$. Since $\sum_j d_j=0$,
\[
 \begin{aligned}
 \frac{\mathrm{d}}{\mathrm{d}v}H_0(0,w(v))
 &=\frac1m\sum_{i<j}(d_i-d_j)
             (\partial_i-\partial_j)H_0(0,w(v))\\
 &\ge\frac{Bv}{m}\sum_{i<j}(d_i-d_j)^2
   =Bv\sum_j d_j^2 .
 \end{aligned}
\]
For each pair we used \eqref{eq:gap2} in the order of the larger
and smaller $d_i,d_j$, since $w_i(v)-w_j(v)=v(d_i-d_j)$.
For $m=1$ the pair sums are empty and $d=0$. Integration completes
the proof in either direction.
\end{proof}

\section{The two derivative inequalities}\label{sec:geometry}

Write $\psi=f''=\sech^2$ and set
\[
 L_T=\psi(2T)\frac{\tanh(2T)}{2T},\qquad
 \alpha_T=\frac{3\sqrt2}{16}\psi(2T),\qquad
 \beta_T=\frac{\sqrt2}{360}L_T .
\]

\subsection{A convolution estimate}

\begin{lemma}\label{lem:convolution}
Let $S=\sum_j b_j U_j$ with $\sum_j b_j^2\le T^2/2$, allowing
an empty sum. The function $g_S(x)=\E\psi(x+S)$ is even and
nonincreasing for $x\ge0$. Moreover,
\begin{equation}\label{eq:conv}
 g_S(x)-g_S(y)\ge\frac{L_T}{2}(y^2-x^2)
 \qquad(0\le x\le y\le T).
\end{equation}
\end{lemma}

\begin{proof}
We first represent $S$ in law as $RU$ for some $R\ge0$ independent
of a uniform $U$ on $[-1,1]$. If $S=0$ almost surely, take $R=0$.
Otherwise, the first nonzero summand has an even density nonincreasing
on the positive half-line. Convolution of any such density $k$ with a
uniform of radius $a>0$ is even and locally absolutely continuous,
with derivative
\[
 \frac{k(x+a)-k(x-a)}{2a}\le0
 \quad\text{for almost every }x>0.
\]
Induction gives the same density property for $S$. For its density
$k$, let $r(v)$ be the radius of the interval $\{k>v\}$, ignoring
endpoints and taking radius zero for the empty set. Integrating
$\one_{\{k(x)>v\}}$ over $v>0$ recovers $k(x)$. Thus the distribution
of $R$ is obtained by taking $r(v)$ with probability measure
$2r(v)\dd v$. In particular,
\[
 \E R^2=3\E S^2=\sum_j b_j^2\le T^2/2,\qquad
 \Prob(R\le T)\ge1/2.
\]

For $r>0$ the derivative of $x\mapsto\E\psi(x+rU)$ is
\[
 \frac{\psi(x+r)-\psi(x-r)}{2r}\le0\qquad(x\ge0).
\]
On $0\le w\le4T^2$ one has
\[
 \frac{\mathrm{d}}{\mathrm{d}w}\psi(\sqrt w)
    =-\psi(\sqrt w)\frac{\tanh(\sqrt w)}{\sqrt w}\le-L_T .
\]
Indeed $\tanh(v)/v=\int_0^1\psi(sv)\dd s$ is nonincreasing for
$v\ge0$, with value $1$ at zero. Thus when $x,r\le T$ the derivative
of the average is at most
$-L_T((x+r)^2-(x-r)^2)/(2r)=-2L_Tx$. This remains true for $r=0$
by continuity. Integrate from $x$ to $y$ and average over $R$,
retaining the quantitative estimate on $\{R\le T\}$ and monotonicity
elsewhere. This proves \eqref{eq:conv}, and evenness follows by
symmetry.
\end{proof}

\subsection{Comparison for the limiting function}

The function $F$ is smooth, by differentiation under the expectation
over a compact cube. The individual symmetries of the $U_j$ imply
evenness in each $z_j$, and joint symmetry together with evenness of
$f$ gives evenness in $h$.

\begin{proposition}\label{prop:gaps}
On $\mathcal S_T$ we have
\begin{align}
 \partial_q\wh F-\partial_i\wh F&\ge\alpha_T,\label{eq:Fq}\\
 (\partial_i-\partial_j)\wh F(0,y)&\ge\beta_T(y_i-y_j)
       \qquad(y_i\ge y_j).\label{eq:Fy}
\end{align}
\end{proposition}

\begin{proof}
Take $h=\sqrt q$, $z_i=\sqrt{y_i}$ and $S=\sum_j z_jU_j/\sqrt2$.
Lemmas~\ref{lem:squares} and~\ref{lem:convolution} yield
\[
 \partial_q\wh F=\frac{\sqrt2}{2}\int_0^1 g_S(vh)\dd v
       \ge\frac{\sqrt2}{2}g_S(h).
\]
For the tail we have the exact formula
\begin{equation}\label{eq:ibp}
 \partial_i\wh F=\frac{\sqrt2}{8}\,
        \E\big[(1-U_i^2)\psi(h+S)\big].
\end{equation}
Indeed, for $z_i>0$ differentiate in $z_i$, divide by $2z_i$, and
apply the identity
$\E[U_i H(U_i)]=\frac12\E[(1-U_i^2)H'(U_i)]$
conditionally on the other uniforms. This identity follows by
integration by parts, and Lemma~\ref{lem:squares} extends
\eqref{eq:ibp} to $z_i=0$. Since $\E S^2\le T^2/6$, we have
$\Prob(|S|\le T)\ge1/2$. Consequently
\[
 \partial_q\wh F-\partial_i\wh F
 \ge\frac{3\sqrt2}{8}g_S(h)
 \ge\frac{3\sqrt2}{16}\psi(2T).
\]

For \eqref{eq:Fy} take $h=0$ and $y_i\ge y_j$ with $i\ne j$.
Let $a=\sqrt{y_i/2}$, $d=\sqrt{y_j/2}$, $U=U_i$, $V=U_j$, and
$R=S-aU-dV$. Averaging the difference in \eqref{eq:ibp} with
the expression obtained by interchanging $U,V$ gives
\[
 (\partial_i-\partial_j)\wh F(0,y)
  =\frac{\sqrt2}{16}\E\Big[(V^2-U^2)
     \big\{g_R(aU+dV)-g_R(aV+dU)\big\}\Big].
\]
Both arguments have absolute value at most
$a+d\le\sqrt{y_i+y_j}\le T$, and
\[
 (aV+dU)^2-(aU+dV)^2=\tfrac12(y_i-y_j)(V^2-U^2).
\]
By evenness and \eqref{eq:conv}, for either sign of $V^2-U^2$
the product inside the expectation is at least
$L_T(y_i-y_j)(V^2-U^2)^2/4$. Finally,
$\E(V^2-U^2)^2=2(1/5-1/9)=8/45$, giving \eqref{eq:Fy}.
\end{proof}

\subsection{Transfer to section volumes}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:derivatives}]
Coordinate reflections in the tail and interchange of the first
two coordinates show that $P_p$ is even in each variable. Both
$P_p$ and $F$ are invariant under permutations of the tail.
Apply Lemma~\ref{lem:squares} to $P_p-F$. All evaluations in
\eqref{eq:squares} stay inside the ball in \eqref{eq:derivatives}.
Thus there is a constant $B_T>0$ such that every gradient and
Hessian entry of $E=\wh P_p-\wh F$ is bounded in absolute value
by $B_T/p$ throughout $\mathcal S_T$. In particular,
\[
 \abs{(\partial_q-\partial_i)E}\le 2B_T/p,\qquad
 \abs{(\partial_i-\partial_j)E}\le(2B_T/p)|y_i-y_j|
\]
by \eqref{eq:cancel}. Choose
\[
 p_T=\max\left\{10,\,2T+4,\,
            \frac{4B_T}{\min\{\alpha_T,\beta_T\}}\right\}.
\]
By \eqref{eq:Fq} and \eqref{eq:Fy} of Proposition~\ref{prop:gaps},
for $p\ge p_T$ both $\wh P_p$ and
$\wh F$ satisfy \eqref{eq:gap1} and \eqref{eq:gap2} with
$A=\alpha_T/2$ and $B=\beta_T/2$. Lemma~\ref{lem:paths} now gives,
for $H=P_p$ or $H=F$,
\begin{equation}\label{eq:strong}
 H(h,z)-H(0,z^*)\ge
    \frac{\alpha_T}{2}h^2+\frac{\beta_T}{4}
        \sum_j\left(z_j^2-\frac{\norm{z}_2^2}{m}\right)^2 .
\end{equation}
At fixed $t$ the factor $D$ is constant, so
\begin{equation}\label{eq:same-angle}
 J_p(h,z)-J_p(0,z^*)=D\big[P_p(h,z)-P_p(0,z^*)\big].
\end{equation}
Since $D\ge1$ and $\alpha_T/2\ge\beta_T/4=c_T$ by \eqref{eq:constant},
this proves \eqref{eq:main} and the asserted comparison for $F$. At a maximum
the two nonnegative terms must vanish, forcing $h=0$ and
$|z_j|=t/\sqrt m$. All these choices give the same volume by
coordinate reflections.
\end{proof}

\begin{corollary}\label{cor:upper}
Under the hypotheses of Theorem~\ref{thm:main}, for $H=J_p$ or $H=F$,
\[
 H(h,z)-H(0,z^*)\le C_T\left[h^2+
    \sum_j\left(z_j^2-\frac{\norm{z}_2^2}{m}\right)^2\right].
\]
\end{corollary}

\begin{proof}
Each ordinary derivative of $F$ of order two or four is bounded by an
absolute constant, since the corresponding derivatives of $f$ are
bounded and $|U_i|\le1$. Proposition~\ref{prop:derivatives} and
Lemma~\ref{lem:squares} therefore bound all gradient and Hessian
entries of both $\wh F$ and $\wh P_p$ by $C_T$. By \eqref{eq:cancel}
the reversed inequalities of Lemma~\ref{lem:paths} hold with
$A=B=2C_T$. Apply the lemma and use \eqref{eq:same-angle} with
$D\le\sqrt{1+T^2}$.
\end{proof}

\section{The section integral and its boundary profiles}\label{sec:kernel}

\subsection{Reduction to two variables}

Write $\rho_p(x)=e^{-|x|^p}$ and $C_p=\int_{\R}\rho_p(x)\dd x$.
Let $X_3,\ldots,X_n$ be independent variables of density $\rho_p/C_p$.
Define
\begin{equation}\label{eq:Kp}
 K_p(h,s)=\frac{\sqrt2\,p}{C_p}\int_{\R}
 \left[\rho_p(r)^2-
 \rho_p\left(r+\frac{hr+s}{p}\right)
 \rho_p\left(r-\frac{hr+s}{p}\right)\right]\dd r .
\end{equation}

\begin{lemma}\label{lem:representation}
We have $A_p(b)=\sqrt2\,2^{-1/p}$ and
\begin{equation}\label{eq:representation}
 P_p(h,z)=\E K_p(h,S_X),\qquad S_X=\frac1{\sqrt2}\sum_j z_jX_j .
\end{equation}
\end{lemma}

\begin{proof}
On a $k$-dimensional subspace $L$ of $\R^d$, integration of
$e^{-\sum_i|x_i|^p}=\int_{\sum_i|x_i|^p}^\infty e^{-v}\dd v$
and scaling give
\[
 \int_L e^{-\sum_i|x_i|^p}\dd x
    =\vol_k(B_p^d\cap L)\int_0^\infty v^{k/p}e^{-v}\dd v .
\]
The common factor cancels in $A_p$, and the integral in the
denominator is $C_p^{n-1}$.

Use the orthonormal coordinates along $u,b$ and the tail. The
hyperplane $a(h,z)^\perp$ is the graph
$x_b=-(hx_u+z\cdot x_{\mathrm{tail}})/p$. Its area element is $D$ times
Lebesgue measure on the base, since the Gram matrix is the identity
plus the outer product of the gradient with itself. Put $x_u=\sqrt2 r$
and $s=z\cdot x_{\mathrm{tail}}/\sqrt2$. The first two standard coordinates
are $r-(hr+s)/p$ and $-r-(hr+s)/p$. Thus
\[
 D^{-1}A_p(a(h,z))=\frac{\sqrt2}{C_p}\,
 \E\int_{\R}
 \rho_p\left(r+\frac{hr+S_X}{p}\right)
 \rho_p\left(r-\frac{hr+S_X}{p}\right)\dd r .
\]
At $(h,z)=(0,0)$ the integral equals $2^{-1/p}C_p$ by scaling.
Subtraction yields \eqref{eq:representation}.
\end{proof}

\subsection{The one-dimensional profiles}

The transition of $\rho_p$ near $1$ takes place on the scale $1/p$.
We use the profiles
\[
 \phi_p(w)=\rho_p(1+w/p),\qquad \phi(w)=\exp(-e^w).
\]
For $1\le k\le5$, $\phi^{(k)}(w)$ is a polynomial in $e^w$ with
zero constant term times $\phi(w)$. In particular,
\begin{equation}\label{eq:phi}
 |\phi^{(k)}(w)|\le Ce^{-c|w|}\quad(1\le k\le5),\qquad
 0\le1-\phi(w)\le e^w .
\end{equation}

\begin{lemma}\label{lem:profiles}
For real $p\ge10$ and $0\le k\le4$,
\begin{equation}\label{eq:profile}
 |\phi_p^{(k)}(w)-\phi^{(k)}(w)|\le (C/p)e^{-c|w|}
 \qquad(w\ge-5p/4).
\end{equation}
On the entire line,
\begin{equation}\label{eq:globalprofile}
 |\phi_p^{(k)}(w)|\le C\big(e^{-c|w|}+e^{-c|w+2p|}\big)
 \qquad(1\le k\le4).
\end{equation}
Also $C_p=2+O(1/p)$ and $C_p\ge2/e$.
\end{lemma}

\begin{proof}
For $w\ge-p/2$ put $a=1+w/p$, $M=a^p$ and $N=e^w$, so $M\le N$.
Differentiation gives
\[
 \begin{aligned}
 \phi_p^{(k)}(w)&=a^{-k}Q_{k,p}(M)e^{-M},\qquad Q_{0,p}=1,\\
 Q_{k+1,p}(v)&=v\big(Q'_{k,p}(v)-Q_{k,p}(v)\big)
                   -(k/p)Q_{k,p}(v).
 \end{aligned}
\]
The coefficients of $Q_{k,p}$ are polynomials in $1/p$. The degree
is at most $k$, and the constant term vanishes for $k\ge1$. Setting
$1/p=0$ in the recurrence gives polynomials $Q_{k,\infty}$ satisfying
$\phi^{(k)}(w)=Q_{k,\infty}(N)e^{-N}$.

For $M\le v\le N$ and $1\le\ell\le5$,
\[
 v^\ell e^{-v}\le
 \begin{cases}
 Ce^w,& w\le0,\\
 Ce^{-w/2},&w\ge0.
 \end{cases}
\]
For the second bound use $M\ge1+w$ when $w\ge0$.
Replacing $a^{-k}$ by $1$ costs a factor bounded by $C|w|/p$ in
the difference, and replacing the coefficients of $Q_{k,p}$ by
their limits costs $O(1/p)$ per coefficient. The displayed bounds
apply to all affected monomials, since both changes are trivial
when $k=0$. To pass from $M$ to $N$, note that
\[
 0\le\log N-\log M\le Cw^2/p
\]
by Taylor's formula for $\log(1+x)$ on $x\ge-1/2$. The derivative
of $Q_{k,\infty}(v)e^{-v}$ with respect to $\log v$ is
$Q_{k+1,\infty}(v)e^{-v}$, so the same monomial bounds apply even
for $k=0$. Absorbing $1+|w|+w^2$ into a slower exponential proves
\eqref{eq:profile} on this region.

For $-5p/4\le w\le-p/2$ one has $|1+w/p|\le1/2$.
The function $|1+w/p|^p$ and its first four derivatives are bounded
in absolute value by $2^{4-p}$. Indeed, the factors
$p(p-1)\cdots(p-k+1)/p^k$ are at most one, and the derivatives
extend continuously through $w=-p$ for the real exponents under
consideration. Thus $\phi_p-1$ and its first four derivatives are
$O(2^{4-p})$. Those of $\phi-1$ are $O(e^{-p/2})$ by the polynomial
description above. Reducing $c$ if necessary gives \eqref{eq:profile}.

Reflection about $-p$ gives $\phi_p(w)=\phi_p(-2p-w)$, hence
\eqref{eq:globalprofile} follows from \eqref{eq:profile} and
\eqref{eq:phi}. Finally,
\[
 C_p-2=\frac2p\int_{-p}^\infty
      \big(\phi_p(w)-\one_{\{w<0\}}\big)\dd w .
\]
The integral is bounded by \eqref{eq:profile} and integrability of
$\phi-\one_{\{w<0\}}$. Integrating $\rho_p$ over $[-1,1]$ gives
the stated lower bound.
\end{proof}

\subsection{Approximation of the kernel}

Define the limiting kernel by
\[
 K(h,s)=\frac{\sqrt2}{2}\big(f(h+s)+f(h-s)\big).
\]

\begin{lemma}\label{lem:kernel}
For $p\ge\max\{10,2T+2\}$, $|h|\le T$, $s\in\R$ and $0\le i+j\le4$,
\begin{equation}\label{eq:kernel}
 \big|\partial_h^i\partial_s^j(K_p-K)(h,s)\big|
       \le \frac{C_T}{p}(1+|s|)^5 .
\end{equation}
\end{lemma}

\begin{proof}
On the positive half-line in \eqref{eq:Kp}, put $r=1+v/p$ and
$w_\pm=v\pm(hr+s)$. Set
\[
 I_p(h,s)=\int_{-p}^\infty
      \big[\phi_p(v)^2-\phi_p(w_+)\phi_p(w_-)\big]\dd v .
\]
Reflection of the negative half-line gives
$K_p(h,s)=(\sqrt2/C_p)(I_p(h,s)+I_p(h,-s))$. With
$w_\pm^0=v\pm(h+s)$, the corresponding integral on the line is
\[
 I(h,s)=\int_{\R}
   \big[\phi(v)^2-\phi(w_+^0)\phi(w_-^0)\big]\dd v
    =\log\cosh(h+s).
\]
Indeed, for $y=2e^v$ and $A=\cosh(h+s)$ it becomes
\[
 \int_0^\infty\frac{e^{-y}-e^{-Ay}}{y}\dd y
     =\int_1^A\!\int_0^\infty e^{-by}\dd y\dd b
     =\log A .
\]

For $1\le i+j\le4$ the derivative $\partial_h^i\partial_s^j$ of
the product in $I_p$ is a linear combination of terms
\begin{equation}\label{eq:term}
 r^i\phi_p^{(k)}(w_+)\phi_p^{(\ell)}(w_-),\qquad k+\ell=i+j .
\end{equation}
Indeed, the two operators on the arguments are
$r(\partial_+-\partial_-)$ and $\partial_+-\partial_-$. For $I$ the
same formula holds with $r$ replaced by $1$, profiles $\phi$ and
arguments $w_\pm^0$. Differentiation is valid on compact parameter
sets with $|h|<p$ for $I_p$. There the slopes of $w_\pm$ in $v$ are
bounded away from zero, and \eqref{eq:globalprofile} gives integrable
bounds even with the factor $r^i$. For $I$, \eqref{eq:phi} bounds
the derivatives at both ends of the line and gives cancellation at
negative infinity at order zero.

We repeatedly use the estimate
\begin{equation}\label{eq:affine}
 \int_{\R} |v|^d e^{-c|Av+B|}\dd v\le C_d(1+|B|)^d
 \qquad(1/2\le A\le3/2,\ 0\le d\le4),
\end{equation}
obtained by substituting $Av+B$ for $v$, with $c>0$ fixed.

\smallskip
\noindent\emph{Positive orders for $|s|\le p/4$.}
On $v\ge-p$ the slopes $1\pm h/p$ lie in $[1/2,3/2]$. Evaluating
at $-p$ gives $w_\pm\ge-p-|s|\ge-5p/4$. We compare each term
\eqref{eq:term} with its limiting counterpart in three steps.

First remove $r^i$. The integrated error is bounded by
$C_T(1+|s|)^4/p$, since
$|r^i-1|\le(C/p)(|v|+|v|^4)$ and at least one differentiated
factor decays as $Ce^{-c|w_\pm|}$ by \eqref{eq:profile} and
\eqref{eq:phi}. The other factor is bounded, so \eqref{eq:affine}
applies. Next replace the two profiles one at a time by $\phi$,
keeping their arguments. The integrated error is $O(1/p)$ by
\eqref{eq:profile} and \eqref{eq:affine}, including for a factor
of order zero. Finally change the arguments to $w_\pm^0$. For
$0\le k\le4$, \eqref{eq:phi} gives
\[
 \big|\phi^{(k)}(w_\pm)-\phi^{(k)}(w_\pm^0)\big|
 \le\frac{CT|v|}{p}\int_0^1
    e^{-c|(1\pm\theta h/p)v\pm(h+s)|}\dd\theta .
\]
The cost of both changes is at most $C_T(1+|s|)/p$ after integration.
On the omitted interval $v<-p$ at least one limiting factor has
positive derivative order. Since $w_\pm^0\le v+p/4+T<0$, that
factor is bounded by $Ce^{v+p/4+T}$, giving an integral of order
$O_T(e^{-3p/4})$. We have shown
\[
 \big|\partial_h^i\partial_s^j(I_p-I)(h,s)\big|
     \le (C_T/p)(1+|s|)^4 .
\]
All positive derivatives of $f$ through order five are bounded,
as $f'=\tanh$ and the successive derivatives are polynomials in
$\tanh$. Thus the estimate for $C_p$ in Lemma~\ref{lem:profiles}
gives the same bound for $K_p-K$.

\smallskip
\noindent\emph{Positive orders for $|s|>p/4$.}
Apply \eqref{eq:globalprofile} to a differentiated factor of
\eqref{eq:term} and bound the other factor by a constant. Each
exponential has an affine argument with slope in $[1/2,3/2]$ and
intercept of magnitude at most $T+|s|+2p$. Since
$r^i\le C(1+|v|^4)$ and $p<4|s|$, \eqref{eq:affine} bounds the
integral of the absolute value by
\[
 C_T(1+|s|)^4\le (4C_T/p)(1+|s|)^5 .
\]
The derivatives of $K$ are bounded, so this gives \eqref{eq:kernel}.

\smallskip
\noindent\emph{Order zero.}
For $|s|\le p/4$, integrate the first derivative error along the
segment from $(0,0)$ to $(h,s)$. Both kernels vanish at the origin,
and the fourth power of $1+|s|$ in the small range gives the required
fifth power after integration. For $|s|>p/4$, drop one factor in
the product in \eqref{eq:Kp}. The other has an affine argument of
slope at least $1/2$, so the product integral is at most $2C_p$.
Hence $|K_p|\le Cp$ and $|K|\le C(T+|s|)$ by $f(x)\le|x|$.
These estimates imply \eqref{eq:kernel} since $p<4|s|$.
\end{proof}

\section{Averaging over the tail}\label{sec:average}

The polynomial growth in \eqref{eq:kernel} allows us to control the
error using a tenth moment. We couple each $X_j$ with $U_j$ so that
the errors in the linear form are independent and centered.

\begin{lemma}\label{lem:coupling}
For $p\ge10$ there are independent pairs $(X_j,U_j)$ with the
prescribed marginals such that for every fixed $r\ge1$,
\begin{equation}\label{eq:marginal}
 \norm{X_j}_{L^r}\le C_r,\qquad
 \norm{X_j-U_j}_{L^r}\le C_r/p.
\end{equation}
For $S_U=\sum_j z_jU_j/\sqrt2$ and $\norm{z}_2\le T$ this gives
\begin{equation}\label{eq:sums}
 \norm{S_X}_{L^{10}}\le C_T,\qquad
 \norm{S_X-S_U}_{L^2}\le C_T/p .
\end{equation}
\end{lemma}

\begin{proof}
Independently of the uniforms, take independent $Y_j>0$ with density
$y^{1/p}e^{-y}/Z_p$, where
\[
 Z_p=\int_0^\infty y^{1/p}e^{-y}\dd y=C_p/2 .
\]
The identity follows by integrating
$e^{-x^p}=\int_{x^p}^\infty e^{-y}\dd y$ over $x\ge0$. Put
$X_j=Y_j^{1/p}U_j$. Its density at $x$ is
$\int_{|x|^p}^\infty e^{-y}\dd y/(2Z_p)=\rho_p(x)/C_p$.
The mean value theorem gives
\[
 |y^{1/p}-1|\le p^{-1}|\log y|\max\{1,y^{1/p}\}.
\]
Using $Z_p\ge1/e$, we obtain \eqref{eq:marginal} from the
integrability of $|\log y|^r$ on $(0,1)$ and of
$(1+y)^{r+1}|\log y|^re^{-y}$ on $[1,\infty)$.

In the expansion of the tenth moment of $S_X$, independence and
symmetry leave only powers $2a_j$ with $\sum_j a_j=5$. Each
multinomial coefficient is at most $10!$, and at most five moments
are nontrivial. Thus
\[
 \E |S_X|^{10}\le C\sum_{\sum_j a_j=5}\prod_j |z_j|^{2a_j}
    \le C\Big(\sum_j z_j^2\Big)^5 .
\]
For the second estimate, independence and centering give
$\E|S_X-S_U|^2=\frac12\sum_j z_j^2\,\E|X_j-U_j|^2$.
Apply \eqref{eq:marginal}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:derivatives}]
By symmetry of $S_U$, $F(h,z)=\E K(h,S_U)$. Consider a derivative
with $i$ occurrences of $h$ and $j$ tail indices
$l_1,\ldots,l_j$, possibly repeated, where $0\le i+j\le4$. Put
\[
 M_X=2^{-j/2}\prod_{\nu=1}^j X_{l_\nu},\qquad
 M_U=2^{-j/2}\prod_{\nu=1}^j U_{l_\nu},
\]
with empty products equal to one. Write $K_p^{i,j}$ and $K^{i,j}$
for the corresponding $\partial_h^i\partial_s^j$ derivatives.
Lemma~\ref{lem:representation} gives
\[
 \partial^\gamma P_p=\E\big[M_X K_p^{i,j}(h,S_X)\big],\qquad
 \partial^\gamma F=\E\big[M_U K^{i,j}(h,S_U)\big].
\]
To justify differentiation, apply Lemma~\ref{lem:kernel} with $T+1$
in place of $T$, as permitted by the lower bound on $p$. In each
fixed dimension, on compact neighborhoods in $z$, $|S_X|$ is bounded
by a constant times $\sum_j|X_j|$. The polynomial bounds and existence
of all moments give differentiation and continuity by dominated
convergence. We now estimate the resulting expressions uniformly
in dimension.

Use the coupling of Lemma~\ref{lem:coupling}. By H\"older's
inequality and \eqref{eq:marginal},
\[
 \norm{M_X}_{L^2}\le C,\qquad
 \norm{M_X-M_U}_{L^2}\le C/p .
\]
For $j\ge1$ one replaces a single factor at a time and uses $L^{2j}$
for each factor, which also handles repeated indices. By
\eqref{eq:kernel} and \eqref{eq:sums}, the cost of replacing $K_p$
by $K$ in the derivative formula is at most
\[
 \frac{C_T}{p}\norm{M_X}_{L^2}\,
      \norm{(1+|S_X|)^5}_{L^2}\le C_T/p .
\]
The functions $K^{i,j}$, including $K$ itself, are uniformly
Lipschitz in $s$ by boundedness of the first five derivatives of $f$.
Replacing $S_X$ by $S_U$ therefore costs at most
$C\norm{M_X}_{L^2}\norm{S_X-S_U}_{L^2}\le C_T/p$.
For positive orders $K^{i,j}$ is bounded, so the remaining change
from $M_X$ to $M_U$ costs at most $C/p$. At order zero these
factors agree. This proves \eqref{eq:derivatives}.
\end{proof}

To recover the actual volume deficit, use \eqref{eq:P} to write
\begin{equation}\label{eq:recover}
 J_p(h,z)=D P_p(h,z)-p(D-1)A_p(b),\qquad
 0\le D-1\le T^2/(2p^2).
\end{equation}
Since $0\le F(h,z)\le\sqrt2(T+\E|S_U|)\le C_T$,
Proposition~\ref{prop:derivatives} bounds $|P_p|$ by $C_T$.
Together with $A_p(b)=\sqrt2\,2^{-1/p}$, \eqref{eq:recover} proves
the uniform expansion \eqref{eq:approx}.

\section{The infimum over dimensions}\label{sec:dimensions}

Fix $0<t\le T$. For $H=F$ or $H=J_p$ with $p\ge p_T$, denote the
minimum in tail dimension $m$ by $M_m^H(t)=H(0,z^*)$ and the
infimum over all tail dimensions by $M_\infty^H(t)$. The following
argument applies to both functions before taking any limit in $p$.

\begin{proposition}\label{prop:padding}
The sequence $M_m^H(t)$ decreases strictly to $M_\infty^H(t)$, and
\begin{equation}\label{eq:padding}
 c_T\Big(h^2+\sum_j z_j^4\Big)
 \le H(h,z)-M_\infty^H(t)
 \le C_T\Big(h^2+\sum_j z_j^4\Big)
\end{equation}
whenever $h^2+\norm{z}_2^2=t^2$.
\end{proposition}

\begin{proof}
Appending zero coordinates to $z$ leaves $F$ unchanged. It also
preserves $J_p$ by \eqref{eq:representation} and \eqref{eq:recover}.
Append one zero to the equal tail in dimension $m$. Its new squares
are unequal since $t>0$. The fixed-angle comparison in dimension
$m+1$ of the tail therefore gives $M_m^H(t)>M_{m+1}^H(t)$. The
sequence is bounded below by the uniform bounds for $F$ and $J_p$,
and its limit is the infimum.

For arbitrary $(h,z)$, append $N-m$ zeros, with $N\ge m$, to obtain
$\widetilde z$. The dispersion in the enlarged tail equals
\[
 \sum_{j=3}^{N+2}\left(\widetilde z_j^2-\frac{\norm{z}_2^2}{N}\right)^2
    =\sum_{j=3}^{m+2}z_j^4-\frac{\norm{z}_2^4}{N}.
\]
Apply \eqref{eq:main} for $J_p$ or \eqref{eq:strong} for $F$, and
Corollary~\ref{cor:upper} for the upper bound. Letting $N\to\infty$
proves \eqref{eq:padding}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:limit}]
It remains to identify $M_\infty^F(t)$ and characterize the minimizing
sequences. A direct normal comparison gives
\begin{equation}\label{eq:replacement}
 \left|F(h,z)-\sqrt2\,\E f\left(h+\frac{\norm{z}_2}{\sqrt6}G\right)\right|
 \le C\sum_j |z_j|^3 .
\end{equation}
Indeed, take independent standard normals $G_j$, independent also
of the uniforms, and replace the summands $z_jU_j/\sqrt2$ successively
by $z_jG_j/\sqrt6$. Conditional on the remaining terms, expand $f$
about their sum plus $h$. The two increments are centered with the
same variance $z_j^2/6$, so the expectations through degree two
agree. The sum of the absolute remainder expectations is at most
$C|z_j|^3$ by boundedness of $f'''$ and finiteness of the third
absolute moments. The final normal sum has law $\norm{z}_2G/\sqrt6$,
which proves \eqref{eq:replacement}.

For the equal tail, $\sum_j|z_j^*|^3=t^3/\sqrt m$, so
$M_m^F(t)\to\Lambda(t)$. This identifies $M_\infty^F(t)$, and
\eqref{eq:padding} gives \eqref{eq:gaussgap}. No finite-dimensional
perturbation of positive length attains this infimum. Since
\[
 \norm{z}_\infty^4\le\sum_j z_j^4\le t^2\norm{z}_\infty^2,
\]
the two bounds in \eqref{eq:padding} show that a sequence minimizes
asymptotically exactly when $h\to0$ and $\norm{z}_\infty\to0$.

Finally $M_\infty^{J_p}(t)=I_p^*(t)$. Taking infima in the uniform
estimate \eqref{eq:approx} yields
$|I_p^*(t)-\Lambda(t)|\le C_T/p$. Hence along sequences with
$p\to\infty$, convergence of $J_p$ to $\Lambda(t)$ is equivalent to
$J_p-I_p^*(t)\to0$. Proposition~\ref{prop:padding} gives the same
two conditions on the coefficients, uniformly in $p\ge p_T$.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}